\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=158mm,textheight=237mm,
  headheight=14pt,footskip=23pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Congruent numbers in the classes 5, 6 and 7 modulo 8},
  pdfauthor={MINGZE GAO},
  pdfsubject={Central vanishing for quadratic twists and the rank lower bound},
  pdfkeywords={congruent numbers, elliptic curves, rational triangles, theta series, Lean 4}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem*{rankinput}{Rank lower bound}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\G}{\Z[i]}
\newcommand{\sgn}{\varepsilon_d}
\newcommand{\Leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\rd}{\mathrm{d}}
\newcommand{\e}{\mathrm{e}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\pin}{25d68c071b4859f800ddbe07a3d51f37830104d2}
\newcommand{\up}{https://github.com/openai/math/blob/\pin}
\newcommand{\source}{https://github.com/JonahGao786/effective-bsd/blob/v0.5.0}
\newcommand{\repo}{https://github.com/JonahGao786/effective-bsd}
\begin{document}

\title[Congruent numbers modulo eight]{Congruent numbers in the classes\\
  5, 6 and 7 modulo 8}
\author{MINGZE GAO}
\dedicatory{\normalfont\footnotesize Mathematical proof and Lean formalization by GPT-6.3 Astra in Codex}
\date{20 December 2026}

\begin{abstract}
We prove that every positive integer congruent to $5$, $6$ or $7$
modulo~$8$ is the area of a right triangle with positive rational sides,
using the rank lower bound in OpenAI's Family~386 preprint. For a
squarefree twist $E_d\colon y^2=x^3-d^2x$ we identify the Hasse--Weil
Euler product, including the factor at~$2$, with a weighted sum on the
Gaussian integers. We compute the finite Fourier transform of the
weight and derive the functional equation by Poisson summation. The
odd twists require a change to a sublattice of index two. The even
twists give an eigenfunction on the full lattice. The resulting sign
forces a central zero in the three stated classes. We describe a
Lean~4 proof that matches the analytic calculation to the particular
Euler product of the imported rank theorem, applies the lower bound
at order one and concludes with three positive rational witnesses.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A positive integer $n$ is a \emph{congruent number} if there exist
$a,b,c\in\Q_{>0}$ satisfying
\begin{equation}\label{eq:triangle}
 a^2+b^2=c^2,\qquad ab=2n.
\end{equation}
For instance, $3,4,5$ are the sides of a triangle of area $6$.
Scaling by an integer $r>0$ gives a triangle of area $6r^2$.
The assertion that every positive area in the progression $8k+6$
occurs has an explanation shared by the progressions $8k+5$ and $8k+7$.

\begin{theorem}\label{thm:main}
Every positive integer congruent to $5,6$ or $7\pmod8$ is a congruent number.
\end{theorem}

Write $n=dr^2$ with $d$ squarefree. The elliptic curve of interest is
\begin{equation}\label{eq:Ed}
 E_d\colon y^2=x^3-d^2x.
\end{equation}
A single point of infinite order on $E_d$ produces a triangle of
area $d$, hence one of area $n$. Our argument proceeds by proving
that the Hasse--Weil $L$-function of $E_d$ vanishes at $1$. The
passage from that zero to a point is the deep arithmetic input.

\subsection{The rank theorem used here}
Let $E/\Q$ be an elliptic curve and $p$ a rational prime. Define
the local polynomial $P_{E,p}$ on a minimal integral Weierstrass
model over $\Z_p$ by
\[
 P_{E,p}(X)=
 \begin{cases}
  1-a_p(E)X+pX^2 & \text{good reduction},\\
  1-X & \text{split multiplicative reduction},\\
  1+X & \text{nonsplit multiplicative reduction},\\
  1 & \text{additive reduction}.
 \end{cases}
\]
At a good prime $a_p(E)=p+1-\#\widetilde E(\F_p)$, with the point
at infinity included in the count on the reduced curve. The
variable $s$ has arithmetic normalization, with center $1$.

For $F\colon\C\to\C$ write $\mathcal L(E,F)$ if $F$ is entire and
\begin{equation}\label{eq:product}
 F(s)=\prod_p P_{E,p}(p^{-s})^{-1}\qquad(\Re s>3/2).
\end{equation}
Convergence means that the products over finite sets of rational
primes tend to $F(s)$ as the sets increase under inclusion.
Equality on this open half-plane determines an entire function
uniquely. All complex powers of positive real numbers in this paper
use the real logarithm.

\begin{rankinput}[\cite{rank,ranklean}]
For an elliptic curve $E/\Q$, a function $F$ with $\mathcal L(E,F)$
and an integer $m\geq0$, one has
\begin{equation}\label{eq:lower}
 m\leq \ord_{s=1}F(s)
 \quad\Longrightarrow\quad m\leq\rk_\Z E(\Q).
\end{equation}
\end{rankinput}

This is the rank inequality supplied by the 19~December 2026
edition of the Family~386 rank preprint
\cite[Theorem~1.3]{rank}. If the first $m$ Taylor coefficients
at $1$ vanish, that theorem gives $m$ rational points independent
modulo torsion. The inequality \eqref{eq:lower} is the form exposed
by its Lean implementation \cite{ranklean}. We take this result as
an external theorem. The application below uses $m=1$, even if the
central zero has higher multiplicity. In particular it requires no
nonvanishing calculation for a derivative and no leading coefficient
formula.

\subsection{The residue assertion in the literature}
Birch and Stephens \cite{BS} computed the sign of the functional
equation in this family. Stephens \cite{stephens} deduced the
residue assertion under Selmer's second conjecture. For the sign
table and the deduction under the parity conjecture, see Cowland
Kellock and Dokchitser \cite[Theorem~3.40 and Corollary~3.41]{root}.
In the parity argument
a negative sign forces odd algebraic rank by parity. In the present
argument the same sign forces positive analytic order, to which we
apply \eqref{eq:lower}.

Earlier work also establishes substantial families of congruent
numbers by constructing points. For every fixed positive number of
odd prime factors, Tian \cite[Theorem~1.1]{tian} proves the existence
of infinitely many squarefree congruent numbers with that many odd
prime factors in each of the three classes. Smith \cite{smith}
proves that at least $55.9\%$ of the positive squarefree integers
in their union are congruent. The question here concerns every
member of these classes, including nonsquarefree integers.

There is a short deduction from the criterion in
\cite[Corollary~16.7]{rank}. It is useful to give it explicitly,
since it distinguishes what follows already from the cited preprint
from the analytic argument that we formalize. For $d$ positive and
squarefree put
\[
 (m,t)=\begin{cases}
 (d,2)&d\ \text{odd},\\
 (d/2,4)&d\ \text{even},
 \end{cases}
 \qquad
 R_u=\#\{(x,y,z)\in\Z^3:x^2+ty^2+uz^2=m\}.
\]
Tunnell \cite{tunnell} proved the necessity of $R_8=2R_{32}$
and obtained sufficiency under the rank conjecture. The cited
corollary deduces sufficiency using the rank lower bound.
For the three classes both counts are zero. Indeed, when $d$ is
odd the sets of possible residues of $x^2$ and $2y^2$ modulo $8$
give
\[
 \{0,1,4\}+\{0,2\}=\{0,1,2,3,4,6\}.
\]
The term $uz^2$ vanishes modulo $8$ for either value of $u$.
This excludes $d\equiv5,7\pmod8$. When $d\equiv6\pmod8$ one
has $m\equiv3\pmod4$, whereas $x^2+4y^2+uz^2\equiv0,1\pmod4$.
The criterion, followed by the square scaling in
Section~\ref{sec:rank}, proves Theorem~\ref{thm:main}.

\subsection{The direct calculation and its formalization}
Our purpose is to connect the central zero to the rank theorem
through its exact analytic specification \eqref{eq:product}.
The proof of the application then needs no theorem about ternary
quadratic forms. Two normalization issues play a particular role.
When $d$ is even the displayed model has discriminant valuation
exactly $12$ at $2$, so the usual sufficient test by a strict
inequality does not apply. Moreover, the character at $2$ for
an even twist changes the support of its finite Fourier transform.
Omitting either point would leave the identification of the
$L$-function or the sign incomplete.

Section~\ref{sec:rank} gives the arithmetic deduction, including the
exceptional points and a terminating search for triangle witnesses.
Sections~\ref{sec:euler} and~\ref{sec:series} construct a Gaussian
integer series for the full Euler product. Sections~\ref{sec:fourier}
and~\ref{sec:poisson} compute the finite transform and the theta
transformation. Section~\ref{sec:mellin} continues the series and
isolates the sign. Keeping both signs in the calculation shows why
the three classes arise. A positive sign alone gives no conclusion
about nonvanishing.

The Lean proof adapts the Gaussian character development of
\cite{deicyde}, including its class-$5$ functional equation. We
extend that implementation to the two other negative-sign classes
and compare the resulting series with \eqref{eq:product}.
Earlier Lean work on these twists includes \cite{morley,heckecm}.
Section~\ref{sec:lean} identifies the imported and local results,
and Appendix~\ref{app:checks} describes the evidence for the final
application. This paper expands the short note in \cite{software}.
We make no priority claim for the residue theorem or the sign
calculation.

\section{Triangles and the rank bound}\label{sec:rank}

\subsection{Removing squares}
For a positive integer $n$, let $r$ be the largest positive integer
such that $r^2\mid n$ and put $d=n/r^2$. This is a bounded
construction, since $r\leq\lfloor\sqrt n\rfloor$. If $p^2\mid d$
then $(pr)^2\mid n$, contradicting maximality. Thus $d$ is squarefree.
Multiplication of three side lengths by $r$ gives a bijection from
the solutions of \eqref{eq:triangle} for $d$ to those for $n$, with
inverse division by $r$. In particular
\begin{equation}\label{eq:squares}
 n\text{ is congruent}\quad\Longleftrightarrow\quad d\text{ is congruent}.
\end{equation}
Whenever $4\nmid n$ the integer $r$ is odd. Writing $r=2k+1$ gives
$r^2=4k(k+1)+1\equiv1\pmod8$, and consequently $d\equiv n\pmod8$.
This is why passing to the squarefree part preserves the residue
hypothesis in Theorem~\ref{thm:main}.

\subsection{The exceptional points}
For the next two lemmas $d$ may be any positive integer. The
discriminant of \eqref{eq:Ed} is $-16(4(-d^2)^3)=64d^6\ne0$,
so this equation defines an elliptic curve. Write $O$ for its point
at infinity. The rational roots of $x^3-d^2x$ give all the nonzero
points killed by two. To see that these exhaust the torsion we use a
valuation argument on the normalized coordinate $x/d$.

\begin{lemma}\label{lem:torsion}
The torsion subgroup of $E_d(\Q)$ is
$\{O,(0,0),(d,0),(-d,0)\}$.
\end{lemma}

\begin{proof}
We give the doubling argument of Cruz Cabrera \cite{cabrera}.
An affine point equals its inverse precisely when $y=0$.
Consider $P=(x,y)$ with $y\ne0$. Then $u=x/d$ is different from
$0,1,-1$. The tangent at $P$ is nonvertical, so $2P$ is affine.
Its abscissa is
\[
 x(2P)=\left(\frac{3x^2-d^2}{2y}\right)^2-2x
 =\frac{(3x^2-d^2)^2-8x^2(x^2-d^2)}{4x(x^2-d^2)}
 =\frac{(x^2+d^2)^2}{4x(x^2-d^2)}.
\]
Consequently the same rational function works for all $d$,
\[
 \frac{x(2P)}d=D(u):=\frac{(u^2+1)^2}{4u(u^2-1)}.
\]
For $v=v_2$ normalized by $v(2)=1$, we have
\[
 v(D(u))=2v(u^2+1)-2-v(u)-v(u^2-1).
\]
Comparing the valuations of $u^2$ and $1$ gives
\[
 v(D(u))=
 \begin{cases}
 v(u)-2 & v(u)<0,\\
 -v(u^2-1)& v(u)=0,\\
 -2-v(u)& v(u)>0.
 \end{cases}
\]
Indeed, for $v(u)<0$ both $u^2\pm1$ have valuation $2v(u)$,
and for $v(u)>0$ they are units. In the middle case $u$ is a
quotient of odd integers, so $u^2\equiv1\pmod8$ in $\Z_2$ and
$v(u^2+1)=1$. In all cases $D(u)$ is nonzero with negative valuation.
In particular it lies outside $\{0,1,-1\}$. We may double again,
and from then on the valuation drops by two at each step. The points
$2P,4P,8P,\ldots$ are therefore distinct. This excludes every further
torsion point.
\end{proof}

\begin{lemma}\label{lem:equiv}
The integer $d$ is congruent if and only if $\rk_\Z E_d(\Q)>0$.
\end{lemma}

\begin{proof}
For an abelian group $G$, the map to $G\otimes_\Z\Q$ sends $P$
to zero precisely when a nonzero integer kills $P$, by the description
of tensoring with $\Q$ as localization. Since these images span the
tensor product over $\Q$, positive rank is equivalent to the existence
of an element of infinite order. By Lemma~\ref{lem:torsion}, the latter
condition for $E_d$ amounts to the existence of an affine point
$(x,y)$ with $y\ne0$.
Given such a point, set
\begin{equation}\label{eq:point-triangle}
 (a,b,c)=\frac{1}{|y|}
   \bigl(|x^2-d^2|,\,2d|x|,\,x^2+d^2\bigr).
\end{equation}
All entries are positive since $x(x^2-d^2)=y^2>0$. The identities
\[
 (x^2-d^2)^2+4d^2x^2=(x^2+d^2)^2,\qquad
 ab=\frac{2d|x(x^2-d^2)|}{y^2}=2d
\]
prove the assertion in one direction. Conversely, given
\eqref{eq:triangle} with $n=d$, take
\[
 x=c^2/4,\qquad y=c(a^2-b^2)/8.
\]
Then $x(x^2-d^2)=c^2(c^4-4a^2b^2)/64=y^2$.
But $y=0$ would give $a=b$ and $c/a=\sqrt2$.
\end{proof}

For the direction from positive rank to a triangle it would suffice
to observe that $O$ and the points with $y=0$ are torsion. The full
torsion calculation justifies the converse, which also occurs in the
formal development.

\subsection{The analytic input}
\begin{proposition}[Central vanishing]\label{prop:central}
Suppose $d>0$ is squarefree and $d\equiv5,6$ or $7\pmod8$.
There exists an entire function $F_d$ with $\mathcal L(E_d,F_d)$
and $F_d(1)=0$.
\end{proposition}

We prove this proposition in Sections~\ref{sec:euler}--\ref{sec:mellin}.
Its statement includes the existence of the continuation so that the
application of \eqref{eq:lower} needs no separate modularity hypothesis.

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:central}]
Write $n=dr^2$ as above. The hypothesis excludes multiples of
four, so $d$ lies in the indicated classes. Apply
Proposition~\ref{prop:central}. The constant term in the Taylor
expansion of $F_d$ at $1$ vanishes. By \eqref{eq:lower} with $m=1$,
\[
 1\leq\ord_{s=1}F_d(s)
 \quad\Longrightarrow\quad 1\leq\rk_\Z E_d(\Q).
\]
Now use Lemma~\ref{lem:equiv} and \eqref{eq:squares}.
\end{proof}

\begin{corollary}\label{cor:search}
There is a terminating search for rational sides on the input set in
Theorem~\ref{thm:main}.
\end{corollary}
\begin{proof}
After finding $d$ and $r$ by the bounded search above, increase
$H$ through the positive integers. At height $H$ enumerate all
coprime pairs $(u,v)\in\Z\times\Z_{>0}$ with
$\max(|u|,v)=H$. For the abscissa $x=u/v$ the curve equation reads
\[
 y^2=\frac{u(u^2-d^2v^2)}{v^3}.
\]
The numerator is congruent to $u^3$ modulo $v$, so the fraction is
reduced. For a nonzero rational $y$ to exist it is necessary and
sufficient that
\[
 v=w^2,\qquad u(u^2-d^2v^2)=h^2
 \qquad(w,h\text{ positive integers}).
\]
Indeed, $v^3$ is a square exactly when $v$ is a square, and then
$y=h/w^3$ is a solution. Both tests use integer square roots and
each height involves finitely many pairs. The rank argument gives a
point of infinite order whose reduced abscissa occurs at a finite
height. Thus the search stops. Formula~\eqref{eq:point-triangle}
followed by scaling by $r$ gives the required sides.
\end{proof}

The search uses no a priori height bound. Its termination argument
concerns only the indicated residue classes.

\begin{example}
The following points illustrate \eqref{eq:point-triangle} in all
three classes. Each row gives a triangle of area $d$.
\[
 \begin{array}{c@{\qquad}c@{\qquad}c}
 d&(x,y)&(a,b,c)\\ \hline
 5&(25/4,75/8)&(3/2,20/3,41/6)\\
 6&(12,36)&(3,4,5)\\
 7&(25,120)&(24/5,35/12,337/60)
 \end{array}
\]
Scaling the first row by $3$ gives $(9/2,20,41/2)$ of area $5\cdot3^2=45$.
\end{example}

\section{Local polynomials and the Gaussian point count}\label{sec:euler}

In the analytic argument let $d$ be \emph{any} positive squarefree
integer. Write
\begin{equation}\label{eq:de}
 d=2^\delta e,\quad \delta\in\{0,1\},\quad e\ \text{odd},
 \qquad M=4e.
\end{equation}
For $h\geq1$ put $\e_h(a)=\exp(2\pi i a/h)$. For odd $h$ write
$\chi_h(a)=(a/h)$ for the Jacobi symbol. We use $\chi_1(a)=1$,
including $a=0$. We first calculate the local polynomials, then
realize their reciprocals by a sum over $\Z[i]$. This will explain
the choice of period $M$ in \eqref{eq:de}.

\subsection{The integral model at the bad primes}
We use the transformation laws for Weierstrass equations and the
reduction criterion in \cite[Chs.~III and VII]{silverman}.

\begin{lemma}\label{lem:bad}
The integral equation \eqref{eq:Ed} is minimal at every prime. Its
local polynomial is given by
\[
 P_{E_d,p}(X)=
 \begin{cases}
 1 & p\mid 2d,\\
 1-a_p(E_d)X+pX^2 & p\nmid 2d.
 \end{cases}
\]
\end{lemma}

\begin{proof}
For our equation $c_4=48d^2$ and $\Delta=64d^6$.
At an odd prime, $v_p(\Delta)$ is $0$ or $6$ by squarefreeness.
At $2$ it is $6$ for odd $d$ and $12$ for even $d$.
A change to a Weierstrass equation of smaller discriminant valuation
would transform the invariants to $u^{-4}c_4$ and $u^{-12}\Delta$
for a $u\in\Q_p^\times$ with $v_p(u)>0$. If the new equation were
integral, then $v_p(\Delta)\geq12v_p(u)$. Only $p=2$, $d=2e$ and
$v_2(u)=1$ remain to consider.

In that case $v_2(c_4)=6$. The new invariant would have valuation
$2$ and so would be $4$ modulo~$8$. For any integral Weierstrass
equation over $\Z_2$ we have
\[
 b_2=a_1^2+4a_2,\qquad
 b_4=a_1a_3+2a_4,\qquad c_4=b_2^2-24b_4.
\]
If $a_1$ is odd then $b_2^2\equiv1\pmod8$. Otherwise $4\mid b_2$.
In either case $c_4\equiv0$ or $1\pmod8$, a contradiction.

We can now read off the reduction on \eqref{eq:Ed}. At $p\nmid2d$
the discriminant is a unit. At $p\mid d$ the reduction is the cusp
$y^2=x^3$. At $2$ with $d$ odd the singular point is $(1,0)$.
Writing $x=1+X$ gives $y^2=X^2+X^3$ in characteristic two, or
$(y+X)^2=X^3$. Thus all bad reductions are additive, giving the
claimed polynomials.
\end{proof}

\subsection{The twist at a good prime}
For $p\nmid2d$ put $\chi=\chi_p$ and extend all nontrivial
multiplicative characters of $\F_p^\times$ by zero. Each $x\in\F_p$
gives $1+\chi(x^3-d^2x)$ values of $y$, and there is one point at
infinity. Hence
\begin{equation}\label{eq:trace}
 a_p(E_d)=-\sum_{x\in\F_p}\chi(x^3-d^2x)=\chi(d)a_p(E_1).
\end{equation}
Indeed, $x=dX$ permutes $\F_p$ and the argument of the symbol
becomes $d^3(X^3-X)$. The remaining task is to compute $a_p(E_1)$
with the sign required by the linear coefficient of the Euler
polynomial.

\subsection{Primary associates}
Identify $z=x+iy$ with $(x,y)$ and put $N(z)=z\bar z=x^2+y^2$.
The Gaussian integers $\G$ are Euclidean for $N$. Rounding both
coordinates of a quotient to the nearest integers leaves a difference
of norm at most $1/2$, giving division with a remainder of smaller
norm. In particular we have unique factorization. The units are
$1,-1,i,-i$.

Set $\lambda=2+2i$. A Gaussian integer is \emph{primary} when it
is congruent to $1$ modulo $\lambda$. Since $\lambda$ is associated
to $(1+i)^3$, the residue ring has eight elements, four of which are
units. An element is invertible there precisely when $1+i$ does
not divide it, equivalently when its coordinates have opposite parity.
The four Gaussian units are distinct in the quotient, since the
nonzero differences between them have norm at most four. Thus for
each $z$ of odd norm there is a unique unit $U(z)$ such that
$U(z)z$ is primary. Put $U(z)=0$ at even norm.

Two elementary consequences will be used repeatedly. First, the
product of primary elements is primary, and for every Gaussian unit
$\epsilon$ one has $U(\epsilon z)=\epsilon^{-1}U(z)$. Second,
$\bar\lambda=-i\lambda$, so conjugation preserves primarity.
More explicitly,
\begin{equation}\label{eq:primary}
 a+ib\equiv1\pmod\lambda
 \quad\Longleftrightarrow\quad
 a\ \text{odd},\quad b\ \text{even},\quad a+b\equiv1\pmod4.
\end{equation}
Indeed, dividing $a-1+ib$ by $\lambda$ gives real and imaginary
parts $(a+b-1)/4$ and $(b-a+1)/4$.

\subsection{Gauss and Jacobi sums}
We give the details of the sign in Gauss's point count. For background
on the finite sums see \cite[Chs.~7--9]{ireland}. For a nontrivial
multiplicative character $\eta$ of $\F_p^\times$ write
$G(\eta)=\sum_{x\in\F_p}\eta(x)\e_p(x)$. In the product with
its complex conjugate put $x=ty$ for $y\ne0$. Orthogonality gives
\begin{equation}\label{eq:gaussnorm}
 |G(\eta)|^2
 =\sum_{t\ne0}\eta(t)\sum_{y\ne0}\e_p((t-1)y)
 =(p-1)-\sum_{t\ne0,1}\eta(t)=p.
\end{equation}
Here the inner sum is $p-1$ when $t=1$ and $-1$ otherwise.
For $\chi=\chi_p$ quadratic, changing $x$ to $-x$ gives
$\overline{G(\chi)}=\chi(-1)G(\chi)$, whence
\begin{equation}\label{eq:tausquare}
 G(\chi)^2=\chi(-1)p.
\end{equation}

\begin{lemma}[Gauss's point count]\label{lem:gauss}
For $p\equiv3\pmod4$ prime, $a_p(E_1)=0$. For a prime
$p\equiv1\pmod4$ there exists a primary $\varpi\in\G$ of norm
$p$, and for either such $\varpi$ one has
$a_p(E_1)=\varpi+\bar\varpi$.
\end{lemma}

\begin{proof}
In the first case $\chi(-1)=-1$, so the terms at $x$ and $-x$
in \eqref{eq:trace} cancel. In the second case the cyclic group
$\F_p^\times$ admits a character $\psi$ of order four. Its square
is $\chi$, and its values away from zero are Gaussian units. Put
\[
 J=\sum_{u\in\F_p}\psi(u)\chi(1-u)\in\G.
\]
For each $u\in\F_p$,
\[
 \sum_{x^2=u}\chi(x)=\psi(u)+\overline{\psi(u)}.
\]
At $u=0$ both sides vanish. For a nonsquare the two values on the
right are opposite, while for a nonzero square the two roots have
the same quadratic character since $\chi(-1)=1$, and
$\psi(x^2)=\chi(x)$. Grouping the sum by $u=x^2$ therefore gives
\begin{align*}
 -a_p(E_1)
 &=\sum_x \chi(x)\chi(x^2-1)\\
 &=\sum_u\bigl(\psi(u)+\overline{\psi(u)}\bigr)\chi(1-u)
   = J+\bar J.
\end{align*}

In $G(\psi)G(\chi)$ group the terms by $w=x+y$. The sum for
$w=0$ is zero because $\psi\chi$ is nontrivial. For $w\ne0$
put $x=wu$ and $y=w(1-u)$. The inner character sum becomes
$(\psi\chi)(w)J$, giving
$G(\psi)G(\chi)=J G(\psi\chi)$. Taking absolute squares of this
identity and applying \eqref{eq:gaussnorm} yields $N(J)=p$.

To select the associate, use inversion as in \cite{deicyde}.
For $u\in\F_p\setminus\{0,1\}$,
\[
 \psi(u^{-1})\chi(1-u^{-1})
 =\psi(u)^{-1}\chi(u)\chi(u-1)
 =\psi(u)\chi(1-u).
\]
Only $-1$ is fixed by inversion on this set. Its summand is $1$,
since $\psi(-1)=(-1)^{(p-1)/4}=\chi(2)$. The first equality
follows by evaluating $\psi$ on a generator of $\F_p^\times$.
The second follows from the supplementary law for $2$ when
$p\equiv1\pmod4$. Each of the other
$(p-3)/2$ pairs contributes $2\epsilon$ for a Gaussian unit
$\epsilon$, with $\lambda\mid2(\epsilon-1)$. It follows that
\[
 J\equiv 1+2\frac{p-3}{2}=p-2\equiv-1\pmod\lambda.
\]
Thus $-J$ and $-\bar J$ are primary of norm $p$. They cannot be
associates, since a primary element has a unique primary associate
and $J$ cannot be real. Both are irreducible by their prime norm.
The factorization $p=(-J)(-\bar J)$ and uniqueness show that they
are exactly the two primary elements of norm $p$. This proves the
trace formula.
\end{proof}

\section{From the Euler product to a lattice sum}\label{sec:series}

\subsection{The weight and the modulus}
For a Gaussian integer $z$ define
\begin{equation}\label{eq:weight}
 U_0=U,\qquad
 U_1(z)=
 \begin{cases}
  -U(z) & N(z)\equiv5\pmod8,\\
   U(z) & \text{otherwise},
 \end{cases}
 \qquad
 C(z)=U_\delta(z)\chi_e(N(z)).
\end{equation}
Since $\lambda\mid4$, $U$ has period $4$ in each coordinate.
The same holds for $U_1$, since $(x+4k)^2-x^2=8kx+16k^2$.
Consequently $C$ has period $M=4e$ in each coordinate. A modulus
$8e$ is unnecessary even when $d$ is even.

\begin{lemma}\label{lem:chi}
For odd $N(z)$,
\begin{equation}\label{eq:reciprocity}
 C(z)=U(z)\Leg{d}{N(z)}.
\end{equation}
At even norm both $U_\delta(z)$ and $C(z)$ vanish.
\end{lemma}
\begin{proof}
The parity condition forces one coordinate to be odd and the other
even, so $N(z)\equiv1$ or $5\pmod8$. In particular $N(z)\equiv1
\pmod4$. Quadratic reciprocity gives
\[
 \Leg{e}{N(z)}
 =(-1)^{((e-1)/2)((N(z)-1)/2)}\Leg{N(z)}e
 =\chi_e(N(z)).
\]
This remains true when $e$ and $N(z)$ share a prime, since the two
symbols are then zero. For $\delta=1$ the extra factor
$(2/N(z))$ equals $1$ in class $1$ and $-1$ in class $5$.
This is exactly the change from $U_0$ to $U_1$.
\end{proof}

\subsection{Absolute convergence and the factor of four}
Define
\begin{equation}\label{eq:series}
 T_d(s)=\frac14\sum_{0\ne z\in\G} C(z)z\,N(z)^{-s},\qquad
 b_n=\frac14\sum_{N(z)=n} C(z)z\quad(n\geq1).
\end{equation}
The norm fibers in the second expression are finite. For
$\sigma=\Re s>3/2$, each summand in the first expression is bounded
in absolute value by $|z|^{1-2\sigma}/4$. In the annulus
$2^j\leq |z|<2^{j+1}$ with $j\geq0$ there are at most
$(2^{j+2}+1)^2$ lattice points. The contribution to the absolute
sum is consequently $O(2^{j(3-2\sigma)})$. This proves convergence,
uniformly on each half-plane $\sigma\geq\sigma_0>3/2$. In particular,
\begin{equation}\label{eq:majorant}
 \sum_{n\geq1}|b_n|n^{-\sigma}
 \leq\frac14\sum_{0\ne z\in\G}|z|^{1-2\sigma}<\infty,\qquad
 T_d(s)=\sum_{n\geq1}b_nn^{-s}.
\end{equation}

The four associates of a nonzero $z$ have the same norm and the same
value of $C(z)z$. In every orbit of odd norm exactly one associate
is primary. Thus by \eqref{eq:reciprocity},
\begin{equation}\label{eq:primarysum}
 T_d(s)=
 \sum_{\substack{z\in\G\\ z\equiv 1\bmod\lambda}}
     \Leg{d}{N(z)} z\,N(z)^{-s}.
\end{equation}
The norm-one orbit contributes $1$. In particular $b_1=1$.
On the real axis, the summable majorant in \eqref{eq:majorant} at
$\sigma=2$ dominates the series for every $\sigma\geq2$. Dominated
convergence gives $T_d(\sigma)\to1$ as $\sigma\to+\infty$.
Hence any entire continuation is nonzero as a function.

\subsection{Local comparison}
\begin{proposition}\label{prop:product}
For every positive squarefree $d$ and $\Re s>3/2$,
\begin{equation}\label{eq:EulerIdentity}
 T_d(s)=\prod_p P_{E_d,p}(p^{-s})^{-1}.
\end{equation}
More precisely, $n\mapsto b_n$ is multiplicative, and the generating
series at every rational prime satisfies
\begin{equation}\label{eq:local}
 \sum_{k\geq0}b_{p^k} X^k=P_{E_d,p}(X)^{-1}
 \qquad\text{in }\C[[X]].
\end{equation}
\end{proposition}

\begin{proof}
Every primary $z$ has a unique decomposition as a product of primary
Gaussian primes, up to ordering. Indeed, all its irreducible factors
have odd norm, and replacing them by their primary associates leaves
a unit that is itself primary and therefore equals $1$. The weight
\[
 w_d(z)=z\Leg{d}{N(z)}
\]
on primary elements is completely multiplicative. Every Gaussian
prime $\rho$ divides a rational prime $p$, since it divides the
integer $N(\rho)$ and hence one of its prime factors. Taking
norms in $\rho\mid p$ shows $N(\rho)=p$ or $p^2$.
For coprime $m,n$ a primary element of norm $mn$ has a unique factorization
into primary elements of norms $m$ and $n$, obtained by grouping
the prime factors above rational primes dividing $m$ and $n$.
This also accounts for the empty fibers at even norm. Summing the
weights gives $b_{mn}=b_m b_n$.

For \eqref{eq:local}, multiply the geometric series for the Gaussian
primes above $p$.

\smallskip
\noindent\emph{Primes dividing $2d$.}
If $p=2$, all positive powers have even norm and their coefficients
are zero. If $p$ is odd and divides $d$, the Jacobi symbol vanishes
whenever $p\mid N(z)$. Only the constant term remains. This is the
reciprocal of the additive polynomial of Lemma~\ref{lem:bad}.

\smallskip
\noindent\emph{Split good primes.}
For $p\equiv1\pmod4$ and $p\nmid d$, write
$p=\varpi\bar\varpi$ as in Lemma~\ref{lem:gauss}. An element of
norm $p^k$ has primary associate $\varpi^j\bar\varpi^{k-j}$ for
exactly one $0\leq j\leq k$. The generating series is therefore
\[
 \frac{1}{(1-\chi_p(d)\varpi X)(1-\chi_p(d)\bar\varpi X)}
 =\frac{1}{1-a_p(E_d)X+pX^2}.
\]
The linear coefficient follows from \eqref{eq:trace} and the
quadratic coefficient from $N(\varpi)=p$ and $\chi_p(d)^2=1$.

\smallskip
\noindent\emph{Inert good primes.}
For $p\equiv3\pmod4$, the polynomial $X^2+1$ is irreducible
over $\F_p$. Thus $\G/(p)$ is a field and $p$ stays prime in $\G$.
Its primary associate is $-p$ by \eqref{eq:primary}. Its norm is
$p^2$ and $(d/p^2)=1$ at a good prime. Only even powers of $X$
occur. The series is
\[
 \sum_{j\geq0}(-p)^j X^{2j}=(1+pX^2)^{-1},
\]
as required since the trace is zero.

This proves \eqref{eq:local}. To pass to complex values, fix
$X=p^{-s}$. The subseries at powers of $p$ converges absolutely
by \eqref{eq:majorant}. Multiplication by $P_{E_d,p}(X)$ gives a finite
linear combination of shifts of this subseries, so the formal identity
$P_{E_d,p}(X)\sum_k b_{p^k}X^k=1$ remains true after substitution.
In particular the denominator does not vanish.

For a finite set $S$ of primes, let $\mathcal N(S)$ be the set of
positive integers all of whose prime factors belong to $S$, including
$1$. Absolute convergence permits the finite product expansion
\begin{equation}\label{eq:finiteprod}
 \prod_{p\in S}P_{E_d,p}(p^{-s})^{-1}
   =\sum_{n\in\mathcal N(S)} b_n n^{-s}.
\end{equation}
Given $\epsilon>0$, choose $K$ with
$\sum_{n>K}|b_n|n^{-\sigma}<\epsilon$. Once $S$ contains every
prime at most $K$, no integer $n\leq K$ is omitted. Thus the
difference between \eqref{eq:finiteprod} and $T_d(s)$ has modulus
less than $\epsilon$ for every such $S$. This is precisely the
convergence required by \eqref{eq:product}.
\end{proof}

For example, at $p=5$ one can take $\varpi=-1+2i$. The trace
for $E_1$ is $-2$. The twist by $7$ changes the trace to $2$
because $(7/5)=-1$, whereas the twist by $5$ has additive reduction
and contributes the constant polynomial $1$. At the inert prime
$3$ the base curve has $b_3=0$ and $b_9=-3$. These examples
distinguish the vanishing of a linear coefficient from the absence
of a local factor.

\section{Finite Fourier transforms and the six possible classes}\label{sec:fourier}

We need the finite transform of $C$, including its scalar and its
support. For a function $f$ of period $h$ in both coordinates, set
\begin{equation}\label{eq:transform}
 \widehat f_h(\nu)=
 \sum_{a\in(\Z/h\Z)^2} f(a)\e_h(a\cdot\nu),\qquad
 a\cdot\nu=a_1\nu_1+a_2\nu_2.
\end{equation}
We omit the subscript when the period is clear. This convention uses
the positive exponential and has no normalizing factor. The sign
comes from translating a lattice in Poisson summation. In particular,
for $k\in\Z$,
\begin{equation}\label{eq:orth}
 \sum_{a\bmod h}\e_h(ak)=
 \begin{cases}h&h\mid k,\\0&h\nmid k,\end{cases}
 \qquad
 \widehat{\widehat f}_h(\nu)=h^2 f(-\nu).
\end{equation}
The first identity is the geometric series formula and the second
follows by applying it in both coordinates. Since $C(-z)=-C(z)$,
the square of the transform acts on $C$ by $-M^2$. This leaves a
sign undetermined, which matters at the center.

\subsection{The odd factor}
For the odd part of the modulus the norm character is an eigenfunction
of the transform, even at frequencies with noninvertible norm.

\begin{lemma}\label{lem:odd}
For every odd squarefree integer $e>0$ and $\nu\in\Z^2$,
\begin{equation}\label{eq:odd}
 \sum_{b\bmod e}\chi_e(N(b))\e_e(b\cdot\nu)=e\chi_e(N(\nu)).
\end{equation}
\end{lemma}

\begin{proof}
First take $e=p$ prime and put $\chi=\chi_p$, $\tau=G(\chi)$.
We know $\tau\ne0$ from \eqref{eq:gaussnorm}. For $t\in\F_p$,
\begin{equation}\label{eq:character}
 \chi(t)=\frac1\tau\sum_{u\in\F_p^\times}\chi(u)\e_p(ut).
\end{equation}
For $t\ne0$ change variables to $ut$, using $\chi(t)^{-1}=\chi(t)$.
At $t=0$ both sides are zero. Counting the $1+\chi(t)$ roots of
$x^2=t$ gives, for $u\ne0$,
\[
 \sum_x\e_p(ux^2)
 =\sum_t(1+\chi(t))\e_p(ut)=\chi(u)\tau.
\]
With a linear term present, completing the square gives
\begin{equation}\label{eq:complete}
 \sum_x\e_p(ux^2+rx)
  =\chi(u)\tau\,\e_p\bigl(-r^2/(4u)\bigr),
\end{equation}
where fractions in an additive character are evaluated in $\F_p$.
Here the translation by $r/(2u)$ is valid because $p$ is odd.

Insert \eqref{eq:character} with $t=N(b)$ into the left side of
\eqref{eq:odd}. All sums are finite. Applying \eqref{eq:complete}
twice gives, with $\nu=(r,s)$,
\begin{align*}
 \frac1\tau\sum_{u\ne0}\chi(u)
    \sum_{x,y}\e_p\bigl(u(x^2+y^2)+rx+sy\bigr)
 &=\tau\sum_{u\ne0}\chi(u)\e_p\bigl(-N(\nu)/(4u)\bigr)\\
 &=\tau\sum_{v\ne0}\chi(v)\e_p(-vN(\nu))\\
 &=\tau^2\chi(-N(\nu))=p\chi(N(\nu)).
\end{align*}
The first equality uses $\chi(u)^2=1$, the second uses
$v=(4u)^{-1}$, and the last uses \eqref{eq:tausquare}.
There was no division by $N(\nu)$, so the formula also holds
when $p$ divides it.

Now let $e>1$ be odd and squarefree. Write $e_p'=e/p$ for $p\mid e$
and choose $t_p$ inverse to $e_p'$ modulo~$p$. The Chinese remainder
theorem writes $b=\sum_{p\mid e}e_p't_p b_p\bmod e$, where
$b_p\in\F_p^2$ are independent. Thus
\[
 \chi_e(N(b))=\prod_{p\mid e}\chi_p(N(b_p)),\qquad
 \e_e(b\cdot\nu)=\prod_{p\mid e}\e_p(b_p\cdot t_p\nu).
\]
The transform factors over $p\mid e$. Since
$N(t_p\nu)=t_p^2N(\nu)$ modulo~$p$ and $t_p$ is a unit, each factor
is $p\chi_p(N(\nu))$. Their product proves \eqref{eq:odd}.
For $e=1$ there is one residue pair. Its contribution is $1$ by
the conventions $\chi_1(0)=1$ and $\e_1(0)=1$, agreeing with the
empty product. This includes both $d=1$ and $d=2$ in \eqref{eq:de}.
\end{proof}

\subsection{The factor of period four}
Multiplication by $1+i$ acts on coordinates by the matrix
\[
 J_2=\begin{pmatrix}1&-1\\1&1\end{pmatrix},\qquad
 J_2^{-1}=\tfrac12\begin{pmatrix}1&1\\-1&1\end{pmatrix}.
\]
Consequently $J_2\Z^2$ consists of pairs of equal parity, has index
two in $\Z^2$, and $N(J_2\mu)=2N(\mu)$.

\begin{lemma}\label{lem:two}
The period-four transforms satisfy
\begin{align}
 \widehat U_0(J_2\mu)&=4(1+i)U_0(\mu),&
 \widehat U_0(\nu)&=0\quad(\nu\notin J_2\Z^2),\label{eq:rotation}\\
 \widehat U_1(\nu)&=4iU_1(\nu).\label{eq:eigen}
\end{align}
\end{lemma}
\begin{proof}
Opposite coordinate parity leaves eight pairs modulo~$4$.
For four of them, \eqref{eq:primary} and \eqref{eq:weight} give
\[
\begin{array}{c|rrrr}
 z&(1,0)&(3,2)&(0,3)&(2,1)\\ \hline
 N(z)\bmod8&1&5&1&5\\
 U_0(z)&1&1&i&i\\
 U_1(z)&1&-1&i&-i
\end{array}
\]
The remaining four are their negatives, with opposite weights.
For example, $i(2+i)=-1+2i$ is primary and $N(2+i)=5$, which
accounts for the change of sign in the last column.

Put $S_k=i^k-i^{-k}$. Pair opposite arguments in
\eqref{eq:transform}. With $\nu=(r,s)$ the table gives
\begin{align*}
 \widehat U_0(r,s)&=S_r+S_{-r+2s}+iS_{-s}+iS_{2r+s}\\
                 &=(1-(-1)^s)S_r-i(1-(-1)^r)S_s,\\
 \widehat U_1(r,s)&=S_r-S_{-r+2s}+iS_{-s}-iS_{2r+s}\\
                 &=(1+(-1)^s)S_r-i(1+(-1)^r)S_s.
\end{align*}
Here $S_{-k}=-S_k$, $S_{k+2}=-S_k$ and $S_k=0$ for $k$ even.
The first expression vanishes unless $r,s$ are both odd. In
particular it vanishes off $J_2\Z^2$. At $(r,s)=(x-y,x+y)$
with $x,y$ of equal parity it vanishes as well. For opposite parity,
substituting the four columns for $(x,y)$ gives respectively
\[
 4(1+i),\quad4(1+i),\quad4(-1+i),\quad4(-1+i).
\]
The first equality in \eqref{eq:rotation} follows by oddness. There
is no division by two in $\Z/4\Z$ here. We evaluate at the image
of an integer pair $\mu$.

The second expression vanishes for equal parity of $r,s$.
At the four columns for $(r,s)$ its values are $4i,-4i,-4,4$.
Oddness again gives the other four values, proving \eqref{eq:eigen}.
\end{proof}

\subsection{The sign in the Chinese remainder theorem}
The two moduli $4$ and $e$ are coprime. Parametrize each class
modulo $M$ by
\[
 z=ea+4b,\qquad a\in(\Z/4\Z)^2,\quad b\in(\Z/e\Z)^2.
\]
Indeed, reducing modulo $4$ recovers $ea$ and reducing modulo $e$
recovers $4b$, each with an invertible scalar. This choice splits
the additive character without changing the frequencies,
\[
 \e_M(z\cdot\nu)=\e_4(a\cdot\nu)\e_e(b\cdot\nu).
\]
It does change the argument of $U_\delta$. Since $U_\delta$ is
odd and $e\equiv\pm1\pmod4$, put
\[
 \eta_e=(-1)^{(e-1)/2},\qquad U_\delta(ea)=\eta_e U_\delta(a).
\]
The other character sees $N(4b)=16N(b)$ modulo $e$, and the factor
$16$ is a unit square. Lemma~\ref{lem:odd} therefore gives
\begin{equation}\label{eq:crt}
 \widehat C(\nu)=\eta_e\,\widehat U_\delta(\nu)\,e\chi_e(N(\nu)).
\end{equation}

\begin{proposition}\label{prop:fourier}
Define
\begin{equation}\label{eq:epsilon}
 \sgn=\begin{cases}
  \eta_e\chi_e(2)&d=e,\\
  \eta_e&d=2e.
 \end{cases}
\end{equation}
For odd $d$ the transform vanishes off $J_2\Z^2$ and satisfies
\begin{equation}\label{eq:Codd}
 \widehat C(J_2\mu)=\sgn M(1+i)C(\mu).
\end{equation}
For even $d$ one has
\begin{equation}\label{eq:Ceven}
 \widehat C(\nu)=\sgn MiC(\nu).
\end{equation}
\end{proposition}
\begin{proof}
For odd $d$ use \eqref{eq:rotation} in \eqref{eq:crt}. On the
support we have
\begin{align*}
 \widehat C(J_2\mu)
 &=4e(1+i)\eta_e U_0(\mu)\chi_e(2N(\mu))\\
 &=M(1+i)\eta_e\chi_e(2) C(\mu).
\end{align*}
For even $d$ use \eqref{eq:eigen} instead. The norm in
\eqref{eq:crt} stays $N(\nu)$, so
\[
 \widehat C(\nu)=4ei\eta_e U_1(\nu)\chi_e(N(\nu))
                =Mi\eta_e C(\nu).
\]
Thus the factor $\chi_e(2)$ comes exactly from the change of index
in the odd case. It does not enter the even formula.
\end{proof}

The supplementary law $\chi_e(2)=(-1)^{(e^2-1)/8}$ gives the
following table. The last column gives the transformed weight
divided by $M$. A dash means that the character at $2$ is unused.
\begin{equation}\label{eq:sign-table}
\begin{array}{c@{\qquad}c@{\qquad}ccc@{\qquad}c}
 d\bmod8 &e\bmod8 &\eta_e&\chi_e(2)&\sgn&
 \widehat C/M\text{ at the stated index}\\ \hline
 1&1&+1&+1&+1& (1+i)C(\mu)\\
 3&3&-1&-1&+1& (1+i)C(\mu)\\
 5&5&+1&-1&-1&-(1+i)C(\mu)\\
 7&7&-1&+1&-1&-(1+i)C(\mu)\\ \hline
 2&1,5&+1&\text{--}&+1&i C(\nu)\\
 6&3,7&-1&\text{--}&-1&-i C(\nu)
\end{array}
\end{equation}
In the last column the transform is evaluated at $J_2\mu$ for odd
$d$ and at $\nu$ for even $d$. In particular the two odd classes
$5$ and $7$ give the same negative sign for different reasons.

\section{Poisson summation on the residue classes}\label{sec:poisson}

For $t>0$ set
\begin{equation}\label{eq:thetadef}
 f_t(z)=z\exp(-\pi t|z|^2),\qquad
 \Theta_d(t)=\frac14\sum_{z\in\G} C(z)f_t(z).
\end{equation}
For every $t_0>0$ the summands with $t\geq t_0$ are dominated by
$|z|\exp(-\pi t_0|z|^2)/4$, a summable function of the lattice
point. Thus $\Theta_d$ is continuous on the positive real axis.
We track the signs for the finite and continuous Fourier transforms
separately, using the continuous convention of \cite[Chs.~5--6]{stein}.

\subsection{The transform of a linear polynomial times a Gaussian}
On $\R^2$ put
\[
 \mathcal F f(\xi)=\int_{\R^2} f(x)
   \exp(-2\pi i x\cdot\xi)\,\rd x.
\]
When multiplying by a complex scalar, we identify $x$ and $\xi$
with $x_1+ix_2$ and $\xi_1+i\xi_2$ respectively. The dot product
in the exponent is the real Euclidean pairing.

\begin{lemma}\label{lem:gauss-ft}
For all $\xi\in\R^2$,
\begin{equation}\label{eq:FT}
 \mathcal F f_t(\xi)=-it^{-2}(\xi_1+i\xi_2)
          \exp(-\pi |\xi|^2/t).
\end{equation}
\end{lemma}

\begin{proof}
Consider first
\[
 g_t(u)=\int_{\R}e^{-\pi t x^2} e^{-2\pi i xu}\,\rd x.
\]
Squaring $g_t(0)$ and using polar coordinates gives
$2\pi\int_0^\infty r e^{-\pi t r^2}\,\rd r=1/t$, whence
$g_t(0)=t^{-1/2}$. Differentiation under the integral is justified
by the integrable bound $2\pi |x| e^{-\pi t x^2}$. Integration by
parts then gives
\[
 g_t'(u)=\frac{i}{t}\int_{\R}
   \frac{\rd}{\rd x}\bigl(e^{-\pi t x^2}\bigr)e^{-2\pi i xu}\,\rd x
 =-\frac{2\pi u}{t}g_t(u),
\]
with zero boundary term. Solving the differential equation gives
$g_t(u)=t^{-1/2}\exp(-\pi u^2/t)$. The transform in two variables
of the scalar Gaussian is the product $g_t(\xi_1)g_t(\xi_2)$ by
absolute integrability. Multiplication by $x_j$ on the original
side acts by $-(2\pi i)^{-1}\partial_{\xi_j}$ on the transform,
by the same dominated differentiation. Thus the transform of
$x_j\exp(-\pi t |x|^2)$ is
\[
 -\frac{1}{2\pi i}\frac{\partial}{\partial\xi_j}
   \left(t^{-1}\exp(-\pi |\xi|^2/t)\right)
 =-it^{-2}\xi_j\exp(-\pi |\xi|^2/t).
\]
Combining $j=1,2$ with coefficients $1,i$ proves \eqref{eq:FT}.
\end{proof}

\subsection{Periodization and translation}
For each $t>0$ the $M$-periodic function
\[
 H_t(x)=\sum_{k\in\Z^2} f_t(x+Mk)
\]
is continuous. On every compact set of $x$ one has
$|x+Mk|\geq M|k|/2$ and $|x+Mk|\leq 2M|k|$ for all sufficiently
large $|k|$. These bounds give uniform absolute convergence there.
Integrating over $D=[0,M)^2$ against the negative exponential, we
can therefore compute the Fourier coefficient at $\nu\in\Z^2$ as
\begin{align*}
 \frac{1}{M^2}\int_D H_t(x)e^{-2\pi i x\cdot\nu/M}\,\rd x
 &=\frac{1}{M^2}\sum_k\int_{D+Mk}
        f_t(y)e^{-2\pi i y\cdot\nu/M}\,\rd y\\
 &=\frac{1}{M^2}\mathcal F f_t(\nu/M).
\end{align*}
Here $y=x+Mk$ and $\exp(2\pi i k\cdot\nu)=1$. The translated cells
tile the plane, and $f_t$ is absolutely integrable.

By \eqref{eq:FT} the resulting Fourier series converges absolutely
and uniformly. Its sum is $H_t$, since the difference is a continuous
periodic function with every Fourier coefficient zero. Indeed, the
convolutions of the difference with products of the two one-variable
Fej\'er kernels vanish identically and tend to the difference
uniformly. We thus obtain the translated Poisson formula
\begin{equation}\label{eq:translated}
 \sum_{k\in\Z^2}f_t(a+Mk)=
   \frac{1}{M^2}\sum_{\nu\in\Z^2}
      \mathcal F f_t(\nu/M)\e_M(a\cdot\nu)
 \qquad(a\in\Z^2).
\end{equation}
The positive exponential comes from evaluating the Fourier
\emph{series} at $a$. This accounts for the convention in
\eqref{eq:transform}.

Multiply \eqref{eq:translated} by $C(a)/4$ and sum over a complete
set of residue pairs modulo $M$. On the left we recover
$\Theta_d(t)$. On the right the finite sum can be interchanged
with the absolutely convergent series. Using \eqref{eq:FT} yields
\begin{equation}\label{eq:poisson}
 \Theta_d(t)=\frac{-i}{4M^3t^2}
    \sum_{\nu\in\G}\widehat C(\nu)\nu
         \exp\left(-\frac{\pi N(\nu)}{M^2t}\right).
\end{equation}
Two powers of $M^{-1}$ come from the area of the cell and a third
from evaluating the linear polynomial at $\nu/M$.
\subsection{The two scales}
\begin{proposition}\label{prop:theta}
Let $\sgn$ be as in \eqref{eq:epsilon}, and put
\begin{equation}\label{eq:Ad}
 A_d=\begin{cases}2/M^2&d\ \text{odd},\\
                     1/M^2&d\ \text{even}.
       \end{cases}
\end{equation}
Then
\begin{equation}\label{eq:theta}
 \Theta_d(t)=\sgn A_dt^{-2}\Theta_d(A_d/t)\qquad(t>0).
\end{equation}
\end{proposition}
\begin{proof}
When $d$ is odd, Proposition~\ref{prop:fourier} restricts the sum
in \eqref{eq:poisson} to the image of $J_2$. Every point in this
image is uniquely $\nu=(1+i)\mu$, $\mu\in\G$. Thus no density
factor is needed in the reindexing. Equation~\eqref{eq:Codd} gives
\begin{align*}
 \Theta_d(t)
 &=\frac{-i\sgn M(1+i)^2}{4M^3t^2}
    \sum_{\mu\in\G} C(\mu)\mu
      \exp\left(-\frac{2\pi N(\mu)}{M^2t}\right)\\
 &=\sgn\frac{2}{M^2t^2}\Theta_d\left(\frac2{M^2t}\right).
\end{align*}
One factor of $1+i$ comes from the finite transform and the other
from the linear term $\nu$. Together they give $2i$. The same
factor $2$ in the argument comes from the norm.

When $d$ is even, \eqref{eq:Ceven} applies directly on the full
lattice. Now the scalar is $(-i)\sgn Mi=\sgn M$ and we find
\[
 \Theta_d(t)=\frac{\sgn}{4M^2t^2}
    \sum_{\nu\in\G}C(\nu)\nu
       \exp\left(-\frac{\pi N(\nu)}{M^2t}\right)
   =\sgn\frac{1}{M^2t^2}\Theta_d\left(\frac1{M^2t}\right).
\]
This proves both cases.
\end{proof}

As a check on the scale, $t\mapsto A_d/t$ is an involution and
the product of the two multipliers at $t$ and $A_d/t$ is $1$.
At the fixed point $\sqrt{A_d}$ a negative sign forces
$\Theta_d(\sqrt{A_d})=0$. To obtain a zero of the $L$-function
we must take account of the whole positive axis.

\section{The Mellin transform and the center}\label{sec:mellin}

\subsection{Decay and continuation}
For $t\geq1$, every nonzero lattice point has $N(z)\geq1$.
Splitting the exponential in \eqref{eq:thetadef} into two equal
factors gives the bound
\begin{equation}\label{eq:decay}
 |\Theta_d(t)|\leq K e^{-\pi t/2},\qquad
 K=\frac14\sum_{z\ne0}|z| e^{-\pi N(z)/2}<\infty.
\end{equation}
At the other end, \eqref{eq:theta} and \eqref{eq:decay} imply
\[
 |\Theta_d(t)|\leq K A_d t^{-2}e^{-\pi A_d/(2t)}
        \qquad(0<t\leq A_d).
\]
Thus
\begin{equation}\label{eq:integral}
 I_d(s)=\int_0^\infty\Theta_d(t)t^{s-1}\,\rd t
\end{equation}
is absolutely convergent for every $s\in\C$. More precisely, for
$a\leq\Re s\leq b$ the factor $|t^{s-1}|$ is bounded by $t^{a-1}$
on $(0,1]$ and by $t^{b-1}$ on $[1,\infty)$. The bounds remain
integrable against $|\Theta_d(t)|$ after multiplication by
$|\log t|^k$ for any fixed nonnegative integer $k$. At zero this
follows by substituting $1/t$ for $t$. Dominated differentiation
therefore proves that $I_d$ is entire.

Termwise integration of \eqref{eq:thetadef} needs a separate
estimate. If $\sigma=\Re s>3/2$, Tonelli's theorem and the
substitution $u=\pi N(z)t$ give
\[
 \frac14\sum_{z\ne0}|C(z)z|\int_0^\infty e^{-\pi N(z)t}
                  t^{\sigma-1}\,\rd t
 \leq\frac{\Gamma(\sigma)}{4\pi^\sigma}
             \sum_{z\ne0}|z|^{1-2\sigma}<\infty
\]
by \eqref{eq:majorant}. We can now interchange the complex sum
and integral. The same substitution yields
\begin{equation}\label{eq:gamma}
 I_d(s)=\frac{\pi^{-s}\Gamma(s)}{4}
    \sum_{z\ne0}C(z)zN(z)^{-s}
  =\pi^{-s}\Gamma(s)T_d(s)\qquad(\Re s>3/2).
\end{equation}
The term at $z=0$ was omitted before introducing $N(z)^{-s}$
because $f_t(0)=0$.

The reciprocal gamma function is entire \cite[\S5.2(i)]{dlmf}.
Consequently
\begin{equation}\label{eq:Fd}
 F_d(s)=\pi^s\bigl(1/\Gamma\bigr)(s) I_d(s)
\end{equation}
is entire, including at the nonpositive integers. By
\eqref{eq:gamma} it agrees with $T_d$ in the half-plane of absolute
convergence. Proposition~\ref{prop:product} gives
$\mathcal L(E_d,F_d)$. The limit of $T_d(\sigma)$ as
$\sigma\to+\infty$ shows that $F_d$ is not identically zero.

\subsection{Reflection and the central value}
Changing variables $t=A_d/u$ in \eqref{eq:integral}, then applying
\eqref{eq:theta} at $A_d/u$, gives
\begin{align}
 I_d(s)
 &= A_d^s\int_0^\infty\Theta_d(A_d/u)u^{-s-1}\,\rd u\notag\\
 &=\sgn A_d^{s-1}\int_0^\infty\Theta_d(u)u^{1-s}\,\rd u
  =\sgn A_d^{s-1}I_d(2-s).\label{eq:mellin}
\end{align}
All integrals here converge absolutely. The symmetric normalization
is therefore
\begin{equation}\label{eq:completed}
 \Lambda_d(s)=A_d^{-s/2} I_d(s),\qquad
 \Lambda_d(s)=\sgn\Lambda_d(2-s).
\end{equation}
To compare with the convention using $2\pi$, set
\[
 B_d=\frac4{A_d}=\begin{cases}
       32d^2&d\ \text{odd},\\
       16d^2&d\ \text{even}.
       \end{cases}
\]
Indeed, $M=4d$ for odd $d$ and $M=2d$ for even $d$. On
$\Re s>3/2$ this gives
\[
 \Lambda_d(s)=\left(\frac{\sqrt{B_d}}{2\pi}\right)^s
                     \Gamma(s)F_d(s).
\]
The entire left side supplies the continuation of this product.
Only the scale from the lattice calculation enters the proof.
No separate conductor computation is needed.
One can see the cancellation at $s=1$ directly. Split
\eqref{eq:integral} at $\sqrt{A_d}$ and use the substitution from
\eqref{eq:mellin} only in the lower interval. Then
\begin{equation}\label{eq:split}
 I_d(s)=\int_{\sqrt{A_d}}^\infty
   \Theta_d(t)\bigl(t^{s-1}+\sgn A_d^{s-1}t^{1-s}\bigr)\,\rd t.
\end{equation}
At $s=1$ this factor in parentheses is $1+\sgn$, independently
of $t$. In particular, no evaluation of the original Dirichlet
series at $1$ is involved.

\begin{proof}[Proof of Proposition~\ref{prop:central}]
For a positive squarefree $d$ congruent to $5,6$ or $7$ modulo~$8$,
the table \eqref{eq:sign-table} gives $\sgn=-1$.
Equation~\eqref{eq:split} gives $I_d(1)=0$ and
\eqref{eq:Fd} gives $F_d(1)=\pi I_d(1)=0$. We have already shown
$\mathcal L(E_d,F_d)$, as required.
\end{proof}

In fact the order at $1$ is odd in these three classes. Expand
$\Lambda_d(1+w)$ at $w=0$. By \eqref{eq:completed} its nonzero
coefficients occur at exponents $k$ with $(-1)^k=\sgn$. There
is a first such coefficient since $\Lambda_d$ is not identically
zero. Its index is also the order of $F_d$ at $1$, since the
factor relating these two functions is holomorphic and nonzero
near $1$. For $\sgn=+1$ the order is even and may be zero.
The sign alone cannot establish nonvanishing in the other three
classes. Nor is the residue condition necessary for congruence.
For example, $34\equiv2\pmod8$ and $17^2+144^2=145^2$, so the
triangle with sides $17/6,24,145/6$ has area $34$.

\section{The Lean formalization}\label{sec:lean}

\subsection{Matching the analytic statements}
The formalization uses Lean~4.34.1 and Mathlib at
\href{https://github.com/leanprover-community/mathlib4/commit/d13f23b723b8a846827a245b89c10fc7d3f11612}{\code{d13f23b7}}.
The relevant distinction is between two definitions of the
$L$-function. Mathlib's Dirichlet coefficients for a number field
use local data indexed by prime ideals. The predicate
\code{EllipticRank.IsLFunction} of \cite{ranklean} requires complex
differentiability on all of $\C$ and a \code{HasProd} statement
over rational primes at every $s$ with $\Re s>3/2$. It evaluates
each local polynomial after base change to $\Q_p$ using $\Z_p$.
Equality of the formal coefficients alone would leave the convergence
requirement unresolved.

For a squarefree twist, the development computes the local polynomials
in both settings. Write $b_n$ for the resulting Dirichlet coefficients and set
$f_k=b_{p^k}p^{-ks}$. At good primes put $\alpha=a_pp^{-s}$
and $\beta=p^{1-2s}$, and at bad primes put $\alpha=\beta=0$.
They satisfy
\[
 f_0=1,\qquad f_1=\alpha,\qquad
 f_{k+2}=\alpha f_{k+1}-\beta f_k.
\]
Equation~\eqref{eq:majorant} gives absolute summability over powers
of $p$. We may therefore sum the recurrence
to obtain $(1-\alpha+\beta)\sum_{k\geq0}f_k=1$. Multiplicativity
identifies the product of these subseries with the Dirichlet series.
In \href{\source/lean/A1/OAI.lean}{\code{A1.OAI}} the theorem
\code{isLFunction_iff} states, for squarefree $d\in\N$ and
$F\colon\C\to\C$,
\[
 \mathcal L(E_d,F)\ \Longleftrightarrow\
 \begin{cases}
 F\text{ is entire},\\
 F(s)=E_d.\mathsf{LSeries}(s)\text{ whenever }\Re s>3/2.
 \end{cases}
\]
The reverse implication uses the product just obtained. The forward
one uses uniqueness of the product limit. For $d$ in the three
residue classes, \code{exists_central_zero_OAI} applies the reverse
implication to the constructed continuation and supplies
Proposition~\ref{prop:central}. The companion result
\code{central_vanishing_OAI} uses the forward implication to deduce
$F(1)=0$ for any $F$ satisfying $\mathcal L(E_d,F)$.

\subsection{Normalization of the shifted kernels}
The analytic development first works with a pair of shifts $a,b$.
Its \code{gaussTheta} is the product expansion of
\[
 \vartheta_{a,b}(t)=\sum_{m,n\in\Z}
 (m+a+i(n+b))\exp\bigl(-\pi t((m+a)^2+(n+b)^2)\bigr).
\]
In the real part one uses the odd kernel in the first coordinate
and the even kernel in the second. The imaginary part reverses the
roles. The Gaussian bounds give absolute convergence of both
products. The dual expression uses the sine and cosine kernels
and includes the factor $-i$ from \eqref{eq:FT}.

Set $c=C/4$ and write $j=(j_1,j_2)$ with $0\leq j_1,j_2<M$.
The formal series \code{twistedL} is $T_d$ on $\Re s>3/2$.
To compare the completed functions, write each lattice vector as
$j+M(m,n)$. Its length scales by $M$ relative to the shifted vector,
and the linear weight scales by the same factor. Thus
\[
 \Theta_d(t)=M\sum_j c(j)\vartheta_{j_1/M,j_2/M}(M^2t).
\]
The formal function \code{lambdaC} is the sum of the Mellin
transforms of these shifted kernels with coefficients $c(j)$.
Changing variables to $M^2t$ explains the factor $(M^2)^{-s}$
in \href{\source/lean/A1/Dual.lean}{\code{lambdaC_eq}}, which gives
\begin{equation}\label{eq:lambdaC}
 I_d(s)=\pi^{-s}\Gamma(s)T_d(s)
       =M(M^2)^{-s}\,\mathsf{lambdaC}(M,c,s)
       \qquad(\Re s>3/2).
\end{equation}
It follows by entireness and the identity theorem that
$\mathsf{lambdaC}(M,c,s)=M^{2s-1}I_d(s)$ for all $s$.
For instance, at the center the formal expression is $M I_d(1)$.

With $L_c(s)=\mathsf{lambdaC}(M,c,s)$, substituting into
\eqref{eq:mellin} gives
\[
 L_c(2-s)=\sgn(M^4 A_d)^{1-s} L_c(s).
\]
In particular the factor inside the power is $2M^2$ for odd twists
and $M^2$ for even twists. The Lean proof of the three central zeros
uses only the comparison with the gamma product on $\Re s>0$.
In class $5$, \code{functionalEquation5} gives the reflected identity
in the strip $0<\Re s<2$, which contains $1$. In class $7$ the
proof applies \code{lambdaC_one_rotated} to \eqref{eq:Codd}. In
class $6$ it writes $d=2e$ with $e\equiv3\pmod4$ and applies
\code{lambdaC_one_eigen} to \eqref{eq:Ceven}. The common conclusion
is \code{central_vanishing} for every continuation in these classes.
The simultaneous calculation of all six signs in
Section~\ref{sec:fourier} explains the cases mathematically.
The Lean target only requires the three negative signs.

\begin{table}[ht]
\caption{Selected declarations in the application \cite{software}.
Names in the last column omit namespaces.}\label{tab:guide}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Step & Source module & Declaration\\
\midrule
Lemma~\ref{lem:equiv} & \code{EffectiveBSD.Curve} & \code{congruent_iff_rank}\\
Lemma~\ref{lem:bad} & \code{A1.Padic} & \code{localPolynomial_eq}\\
Lemma~\ref{lem:gauss} & \code{A1.Gauss} & \code{gauss_jacobi}\\
Equation~\eqref{eq:reciprocity} & \code{A1.Weights} & \code{weighted_jacobi}\\
Equation~\eqref{eq:series} & \code{A1.Theta} & \code{LSeries_eq_twistedL}\\
Proposition~\ref{prop:product} & \code{A1.OAI} & \code{euler_product}\\
Class $7$, \eqref{eq:Codd} & \code{A1.FourierThree} & \code{cdFourier_seven}\\
Class $6$, \eqref{eq:Ceven} & \code{A1.FourierThree} & \code{cdFourier_even}\\
Equation~\eqref{eq:lambdaC} & \code{A1.Dual} & \code{lambdaC_eq}\\
Classes $6,7$ & \code{A1.Central} & \code{central_six}, \code{central_seven}\\
Class $5$ & \code{A1.GaussLink} & \code{functionalEquation5}\\
Proposition~\ref{prop:central} & \code{A1.OAI} & \code{exists_central_zero_OAI}\\
Theorem~\ref{thm:main} & \code{ResidueA1} & \code{congruent_of_mod8}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The final proof term}
Let $H(n)$ denote the residue condition in Theorem~\ref{thm:main}
and $T(n)$ the existence of three positive rational sides satisfying
\eqref{eq:triangle}. In \code{Family386.Residue} the declaration
\code{congruent_of_mod8_of_lower} proves
\[
 \mathsf{Lower}\longrightarrow\forall n\in\N,\ H(n)\longrightarrow T(n).
\]
Its premise is the upstream proposition \eqref{eq:lower}.
Here are the main steps of this implication.

\begin{enumerate}
\item The first step reduces $T(n)$ to $T(d)$ by
\code{congruent_iff_squarefreePart}. Since $4\nmid n$, the lemma
\code{squarefreePart_mod8_eq} transfers $H(n)$ to $H(d)$. For
$d>0$, \code{congruent_iff_rank} reduces the goal to nonzero rank.
\item \code{congruent_curve_central_zero} specializes
\code{exists_central_zero_OAI} to this curve. Its witness is an
entire $F$ satisfying both the product predicate and $F(1)=0$.
The existence step uses \code{exists_central_zero}, which combines
a continuation theorem for squarefree twists with the three cases
of \code{central_vanishing}.
\item Analyticity at $1$ and the value $F(1)=0$ imply that
\code{analyticOrderAt} is nonzero in $\N\cup\{\infty\}$ and
hence at least one. Lean compares the natural number $1$ first
with this order and then, by \code{Lower}, with the cardinal
$\Z$-rank of $E_d(\Q)$. This avoids any coercion directly from
an extended natural number to a cardinal.
\end{enumerate}

The \href{\source/verification/upstream/ResidueA1.lean}{entry point}
imports \code{OAI.NumberTheory.BSD} and \code{Family386.Residue}.
Given \code{h} proving $H(n)$, it applies
\begin{center}
\small\code{congruent_of_mod8_of_lower OAI.NumberTheory.BSD.rankLowerBound h}
\end{center}
The term for \code{rankLowerBound} uses \code{independentPoints}
and \code{HasPoints.le_rank}. The former invokes
\code{RADCOM.independent}, which itself invokes
\code{EllipticRank.upper}. Thus although the application uses only
the lower inequality, its upstream proof depends internally on an
upper bound. The resulting theorem
\code{EffectiveBSD.congruent_of_mod8} has type
\[
 \forall n\in\N,\quad H(n)\ \Longrightarrow\
 \exists a,b,c\in\Q,\quad
 a>0\ \land\ b>0\ \land\ c>0\ \land\ a^2+b^2=c^2\ \land\ ab=2n.
\]
Here $n$ is implicit in Lean. The condition $H(n)$ already
excludes zero. No rank hypothesis remains in the theorem.

\subsection{Provenance}
This article expands the four-page note distributed with
\cite{software}. The formal work on the local models, Gauss's count, the twisted
coefficients, the shifted kernels and the class-$5$ functional
equation builds on \cite{deicyde}. The port to Lean~4.34.1 adds
the other two residue calculations and the comparison with the
prime-indexed product. The torsion argument and the equivalence with
a signed triangle are adapted from \cite{cabrera}. For positive area,
taking absolute values converts that convention to positive sides.
The \href{\source/lean/A1/NOTICE.md}{source mapping} and
\href{\source/NOTICE}{notices} in \cite{software} describe the
adaptations. Table~\ref{tab:guide} identifies the parts of the
development used here.

\appendix
\section{Verification and reproducibility}\label{app:checks}

Theorem~\ref{thm:main} is target A1 in version~0.5.0 of
\cite{software}. The \href{https://archive.softwareheritage.org/swh:1:rev:46a284a75374cdfada7b9e8b0bf827ac27f28db6/}{archived source}
is revision \code{46a284a7} of \code{JonahGao786/effective-bsd}.
The release fixes the Family~386 source at
\begin{center}
\small\href{https://github.com/openai/math/commit/\pin}{\texttt{\pin}}.
\end{center}
The upstream edition is dated 19~December 2026 and the merge
20~December UTC. After the \href{\source/verification/a1/RESULTS.md}{initial checks},
version~0.5.1 \cite{replay} recorded the replays at revision
\href{\repo/commit/74b3dad08d5af1b46380f6fcd8aa1ed47bf7cb9f}{\code{74b3dad0}}.

\subsection{At the source release}
The record covers 33 local Lean files, including two shared statement
files, and 14,602 upstream source modules for the rank target.
The upstream build used 1,119 aggregate units and 68 individual
modules. Aggregation changes scopes and private names. The build
drivers made adjustments, including explicit qualifications and
instance arguments. For the final step, two import-only modules
exposed selected compiled declarations from 14 parts. Lean accepted
the application and the separate
\href{\source/verification/upstream/AuditA1.lean}{expanded statement}
quantifying the three rational witnesses. This procedure differs
from an ordinary file-by-file Lake build.

The 14 parts contain $451{,}437$ entries. Comparing their types
and bodies identified \href{\source/verification/a1/records/attached.txt}{44 repetitions of identical theorems}.
Counting each name once and adding the final theorem gives
$451{,}437-44+1=451{,}394$ reachable declarations, including
$347{,}388$ theorems. The traversal checked the final type, the
application of the lower bound and its dependencies. The \href{\source/verification/a1/records/audit.txt}{axiom reports}
for the lower bound, the implication and the final theorem each list
exactly \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The traversal found no \code{sorryAx}, unsafe or partial declarations
or native decision constants in this closure.

At this stage the type and axioms had been checked. Replaying
every body from an empty environment remained a separate task.

\subsection{Subsequent replays of the selected declarations}
On 20~December 2026, after the source release, the same 14 parts
were imported by \code{A1Proof.olean}, an index containing the
final theorem. Its content matched the accepted application.
The proof bodies gave the 19 direct references selected in
Section~\ref{sec:lean}. Each replay covered the full closure,
including the rank lower bound.

\smallskip
\noindent\textit{Original input.}
Lean4Lean \cite{lean4lean}, built with Lean~4.34.1, ran
\verb|lean4lean --fresh A1Proof| on the unaltered files.
It reported $438{,}803$ declaration additions.
The difference from the count of unique names is accounted for by
grouping constructors, recursors and one additional member of a
mutual inductive block with their inductives,
\[
 451{,}394-11{,}314-1{,}276-1=438{,}803.
\]
Lean4Lean implements the checker in Lean. Its authors describe the
implementation as derived from the C++ kernel, so the two checkers
may share errors.

\smallskip
\noindent\textit{Native kernel and the change of unfolding hints.}
A native replay on the original files reached the host's memory
limit at \code{Config.Flavor.gear}. A separate copy of part~0009
changed the unfolding hints of \code{NormedField.toMetricSpace}
and \code{MetricSpace.toPseudoMetricSpace} from \code{abbrev} to
\code{regular 1}. These hints guide the order in which the kernel
unfolds definitions during a definitional equality test. Both
definitions retained their bodies. The preparation program read back
all $32{,}688$ declarations of this part, restored the two hints
in memory for comparison and checked agreement with the source,
using expression equality up to binder names. The other 13 parts
and the index were unchanged.

The first successful native check used a copy of the Lean~4.34.1
\href{https://github.com/leanprover/lean4/blob/v4.34.1/src/Lean/Replay.lean}{replay procedure}
with a different namespace and progress logging. Starting from an
empty environment, the driver replayed the declarations in the native
kernel and compared their types and bodies with the input. It
reported all $451{,}394$ declarations and $9{,}342$ additional
kernel-generated recursors. The stock \code{leanchecker} supplied
with Lean~4.34.1 completed a fresh replay on the same adjusted copy.
Both used the same kernel. Lean4Lean checked the original files.

All three runs started from an empty environment and returned exit
status zero. Times below are from the process records for these
runs on a single Windows x86-64 host.
\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Checker & Input & End time (UTC) & Elapsed (s)\\
\midrule
Lean4Lean & Original & 11:18:06 & 1,689.78\\
Native with logging & Two hints changed & 11:23:32 & 1,347.43\\
Stock \code{leanchecker} & Two hints changed & 11:32:11 & 1,277.73\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Checking the statement independently}
Replaying a theorem checks a proof against its declared type.
To test whether that type expresses the intended triangle problem,
\code{Target.lean} imports only \code{Init} and defines the closed
proposition \code{A1Expected} using \code{Nat} and \code{Rat}.
Write $P_0$ for its value. It spells out the three remainders and
all five conditions on the sides in Section~\ref{sec:lean}, without
using any project definition.

The driver \code{CheckTarget.lean} reads $P_0$ from the separately
compiled definition. It compared all $1{,}932$ declarations used
transitively by $P_0$ in the original proof environment with their
counterparts in the installed \code{Init}. They agreed. The driver
then asked the native kernel to check two declarations of type $P_0$.
The first body was the constant \code{EffectiveBSD.congruent_of_mod8}.
The second was the stored proof term itself. Both checks succeeded.
Each started with the same imported environment, without adding
\code{A1Expected} to it. The first test checks conversion of the
exported type to $P_0$. The second checks the body directly against
that type. In addition, \code{BundleAudit.lean}, with \code{prelude} and
only \code{import A1Proof}, reproduced the three \verb|#print axioms|
reports directly from the original files.

\subsection{Exchange format and external checkers}
The diagnostic native run supplied the additional recursors needed
for complete inductive blocks. A separate module \code{A1Extra}
contained just these recursors and imported the theorem index. For
export, this module was read with the \emph{original} proof parts,
including their unfolding hints. The 16 files contain
$460{,}780$ entries before the same 44 repetitions are removed,
giving $451{,}394+9{,}342=460{,}736$ distinct declarations.
Grouping the extra recursors with their inductives leaves
$438{,}803$ records.

\begin{samepage}
The program \code{ExchangeA1.lean} used the
\href{https://github.com/leanprover/lean4/tree/v4.37.0/src/LeanExport}{LeanExport writer and parser}
from Lean~4.37.0 compiled with Lean~4.34.1. The writer produced a
newline-delimited JSON file (NDJSON) in format~3.1.0. Reading it
back matched
all $460{,}736$ declarations, including the $347{,}388$ theorem
bodies, definition hints and recursor rules. For expression comparison
the reader discards metadata, clears the \code{nonDep} flag of
\code{let} expressions and compares up to binder names. It rejects
missing and extra declarations.\par
\end{samepage}

Two further checkers from the
\href{https://github.com/leanprover/lean4/releases/tag/v4.37.0}{Windows Lean~4.37.0 distribution}
processed this same file. In \verb|--verified| mode,
\href{https://github.com/leanprover/con-leche}{\code{con-leche}} accepted
$438{,}803$ grouped records. Its log reports two declarations moved
earlier in the checking order and zero synthesized prelude records.
\href{https://github.com/ammkrn/nanoda_lib}{Nanoda} reported
$460{,}736$ declarations checked without errors, with only the
three axioms above permitted. These two tests share an input and
its export procedure.

A separate run of \code{con-leche} read the 16 compiled modules
directly, bypassing NDJSON. An initial attempt hit a memory limit.
With one worker, \verb|--verified --olean| accepted all $438{,}803$
grouped records. This checks a second input path with the same
checker. All three external runs returned exit status zero.
\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Checker & Input & End time (UTC) & Elapsed (s)\\
\midrule
\code{con-leche} & NDJSON & 11:44:07 & 52.50\\
Nanoda & NDJSON & 11:46:53 & 163.28\\
\code{con-leche} & Compiled modules & 11:56:35 & 556.27\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Reproduction}
From the root of the versioned source archive, Python~3.11 or later
can check the finite transforms and example, the local source hashes
and the saved axiom transcript.
\begin{small}
\begin{verbatim}
python verification/a1/check_note.py
python verification/a1/check_sources.py
python verification/a1/check_audit.py verification/a1/records/audit.txt
\end{verbatim}
\end{small}
For a \href{\source/verification/a1/README.md}{source build}, check
out the specified revision of \code{openai/math} in
\code{../openai-math} with LF line endings. In a POSIX shell, with
the pinned toolchain and a fresh output directory, run
\begin{small}
\begin{verbatim}
python verification/a1/check_sources.py --upstream ../openai-math
python verification/a1/verify.py --upstream ../openai-math \
  --out ../a1-run --extract
\end{verbatim}
\end{small}
The second command requests Lake builds, the entry and audit
checks, extraction and fresh replay. Omit \verb|--extract| to stop
after the audit.

For replay on Windows x86-64 use the
\href{\repo/releases/download/v0.5.1/A1Proof-lean4.34.1-windows-x86_64.tar.zst}{compiled proof archive}
and \href{\repo/blob/v0.5.1/verification/a1/REPLAY.md}{replay guide}
in version~0.5.1. Check the archive against the
\href{\repo/blob/v0.5.1/verification/a1/records/proof-manifest.json}{manifest}
before extraction. Compare the 14 files with the SHA-256 digests in the
\href{\source/verification/a1/records/ranges.tsv}{range ledger}.
The digest of the index \code{A1Proof.olean} is
\begin{center}
\small\code{819fbf6468815dde3c6579d92271c533f8f7585ebaf34324c82b42ce52955b77}
\end{center}
\begin{samepage}
With Lean~4.34.1 and Lean4Lean at the revision in
\cite{lean4lean}, set \code{LEAN_PATH} to the directory containing
these original files and run
\begin{small}
\begin{verbatim}
lean4lean --fresh A1Proof
\end{verbatim}
\end{small}
\end{samepage}

For the native run set \code{LEAN_PATH} to the separate directory
with the two adjusted hints. The digest of the modified file
\code{A1Part0009.olean} is
\begin{center}
\small\code{8cd619715035a9b52ecd0b38b5a04161fadf3927ed2af9d6c7f383a7fb0e7a3f}
\end{center}
Check this copy with the stock executable
\begin{small}
\begin{verbatim}
leanchecker --fresh -v A1Proof
\end{verbatim}
\end{small}
The driver \href{\repo/blob/v0.5.1/verification/a1/verify_parts.py}{\code{verify_parts.py}} also performs the two statement
checks. Running it with \verb|--inventory-only| stops after checking
the inventory and the statement. The
\href{\repo/releases/download/v0.5.1/A1Extra-lean4.34.1-windows-x86_64.zip}{recursor archive}
provides \code{A1Extra.olean}. This file can also be generated with
the logging driver.

For direct checking, extract both archives on the same drive.
From \code{verification/a1}, pass both directory paths and the
pinned executable path to \href{\repo/blob/v0.5.1/verification/a1/verify_direct.py}{\code{verify_direct.py}}.
\begin{small}
\begin{verbatim}
python verify_direct.py A1Proof A1Extra --con-leche PATH --jobs 1
\end{verbatim}
\end{small}
\begin{samepage}
Direct checking requires neither Lean nor the NDJSON file.
To reproduce the exchange, give
\href{\repo/blob/v0.5.1/verification/a1/interchange.py}{\code{interchange.py}}
the original proof directory, \code{A1Extra.olean} and the path to
Lean~4.37.0. Keep Lean~4.34.1 on the command path. The
$8{,}969{,}241{,}942$-byte export had SHA-256 digest
\begin{center}
\small\code{85fae4fed0e4dbc4bf37b2e1809214c3129b1b9d2f79837d2c1f3c6effedaf52}
\end{center}
\end{samepage}
The verification concerns the selected compiled proof of
Theorem~\ref{thm:main}. It does not certify the search in
Corollary~\ref{cor:search}, a decision procedure for arbitrary
inputs or the remaining applications in the Family~386 manuscripts.

\end{document}